\documentclass[11pt,reqno]{amsart}
\usepackage[margin=0.95in,top=0.85in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{graphicx,float,booktabs,array,enumitem,tikz,xcolor}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks]{hyperref}
\definecolor{accent}{RGB}{32,74,135}
\definecolor{softbg}{RGB}{246,248,252}
\definecolor{softborder}{RGB}{185,198,220}
\definecolor{teal}{RGB}{0,110,110}
\definecolor{rust}{RGB}{170,60,30}
\hypersetup{pdfauthor={David Tarkenton},pdftitle={The Sharp Weighted Gaussian Zero Theorem}}
\newcommand{\sha}[4]{\texttt{#1}\allowbreak{}\texttt{#2}\allowbreak{}\texttt{#3}\allowbreak{}\texttt{#4}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{remark}{Remark}
\author{David Tarkenton}
\date{}
\makeatletter
\let\orig@setauthors\@setauthors
\def\@setauthors{%
  \orig@setauthors
  \par\vspace{5pt}%
  \vspace{3pt}%
  {\centering\normalfont\footnotesize December 30, 2026\quad (revised January 2, 2027)\par}%
}
\makeatother
\title{The Sharp Weighted Gaussian Zero Theorem}
\begin{document}
\begin{abstract}
For $m\ge1$ and $d\ge0$, the maximum number of distinct real zeros
of a nonidentically zero sum of $m$ Gaussians with real polynomial
weights of degree at most $d$ is $Z(m,d)=r(d)(m-1)+d$, where
$r(d)=2\lfloor(d+2)/2\rfloor$. The upper bound holds for arbitrary
real centers and positive variances. We show that every set of
$Z(m,d)$ real points symmetric about zero occurs as the entire zero
set of a mixture with center zero, distinct variances and weights of
parity $d$. The construction combines interpolation in the squared
variable with a Rolle bound for exponential polynomials. The four
statements of the main theorem are formalized in Lean~4.
\end{abstract}
\maketitle

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.02cm,y=0.16cm,>=Stealth]
  \draw[->,thick] (0,0) -- (7.6,0) node[right] {$d$};
  \draw[->,thick] (0,0) -- (0,50) node[above] {$Z(m,d)$};
  \foreach \y in {10,20,30,40,50} \draw[softborder] (0,\y) -- (7.4,\y) node[left,inner sep=1pt,text=black] at (0,\y) {\y};
  \foreach \x in {0,1,2,3,4,5,6} \draw[softborder] (\x,0) -- (\x,49) node[below,text=black] at (\x,0) {\x};
  \draw[accent,thick,mark=*,mark options={fill=white}] plot coordinates { (0,0) (1,1) (2,2) (3,3) (4,4) (5,5) (6,6) };
  \draw[teal,thick,mark=*,mark options={fill=white}] plot coordinates { (0,2) (1,3) (2,6) (3,7) (4,10) (5,11) (6,14) };
  \draw[rust,thick,mark=*,mark options={fill=white}] plot coordinates { (0,4) (1,5) (2,10) (3,11) (4,16) (5,17) (6,22) };
  \draw[accent,thick,mark=*,mark options={fill=white}] plot coordinates { (0,6) (1,7) (2,14) (3,15) (4,22) (5,23) (6,30) };
  \draw[teal,thick,mark=*,mark options={fill=white}] plot coordinates { (0,8) (1,9) (2,18) (3,19) (4,28) (5,29) (6,38) };
  \draw[rust,thick,mark=*,mark options={fill=white}] plot coordinates { (0,10) (1,11) (2,22) (3,23) (4,34) (5,35) (6,46) };
  \node[anchor=west,font=\small] at (6.25,6) { $m=1$ };
  \node[anchor=west,font=\small] at (6.25,14) { $m=2$ };
  \node[anchor=west,font=\small] at (6.25,22) { $m=3$ };
  \node[anchor=west,font=\small] at (6.25,30) { $m=4$ };
  \node[anchor=west,font=\small] at (6.25,38) { $m=5$ };
  \node[anchor=west,font=\small] at (6.25,46) { $m=6$ };
  \node[anchor=west,font=\footnotesize,text=black] at (0.25,47) {$Z(m,d)=r(d)(m-1)+d$};
\end{tikzpicture}
\caption{The sharp bound $Z(m,d)$ for $1\le m\le 6$ and $0\le d\le 6$.
For fixed $d$, each added component raises $Z$ by $r(d)$. In our
construction the origin is a zero exactly when $d$ is odd.}
\label{fig:budget}
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.0cm,>=Stealth]
  \draw[->,thick] (-3.4,2.6) -- (3.4,2.6) node[right] {$y=x^2$};
  \foreach \x/\lab in {-2/1,0/2,2/3} {
    \fill[accent] (\x,2.6) circle (2.2pt);
    \node[above] at (\x,2.75) {$s=\lab$};
  }
  \node[left] at (-3.55,2.6) {$S$};
  \draw[->,thick] (-3.4,0) -- (3.4,0) node[right] {$x$};
  \fill[rust] (0,0) circle (2.2pt); \node[below] at (0,-0.15) {$0$};
  \foreach \x/\lab in {-3.0/-\sqrt{3},-2.0/-\sqrt{2},-1.1/-1,1.1/1,2.0/\sqrt{2},3.0/\sqrt{3}} {
    \fill[teal] (\x,0) circle (2.2pt);
    \node[below] at (\x,-0.15) {$\lab$};
  }
  \draw[accent,->,thick] (-2,2.45) .. controls (-1.9,1.6) and (-1.3,0.9) .. (-1.1,0.2);
  \draw[accent,->,thick] (-2,2.45) .. controls (-1.2,1.6) and (-0.1,0.9) .. (1.1,0.2);
  \draw[accent,->,thick] (0,2.45) .. controls (-0.6,1.6) and (-1.8,0.9) .. (-2.0,0.2);
  \draw[accent,->,thick] (0,2.45) .. controls (0.6,1.6) and (1.8,0.9) .. (2.0,0.2);
  \draw[accent,->,thick] (2,2.45) .. controls (1.2,1.6) and (-2.2,0.9) .. (-3.0,0.2);
  \draw[accent,->,thick] (2,2.45) .. controls (2.2,1.6) and (3.0,0.9) .. (3.0,0.2);
\end{tikzpicture}
\caption{For $m=2$, $d=2$ and $S=\{1,2,3\}$, the three prescribed
roots in $y=x^2$ give the six roots $\pm\sqrt{s}$ in $x$. The origin
is marked for reference. It is not a root in this example.}
\label{fig:doubling}
\end{figure}

\section{Introduction}

Fix $m\ge 1$ and a degree bound $d$. A polynomially weighted Gaussian
mixture is a function
\begin{equation}
  M(x)=\sum_{i=1}^{m} P_i(x)\,
  \exp\!\left(-\frac{(x-\mu_i)^2}{2t_i}\right),
  \qquad t_i>0,
  \label{eq:mixture}
\end{equation}
where each $P_i$ is a real polynomial of degree at most $d$. At a
zero of $M$, either all the weights vanish or the nonzero summands
cancel. We exclude the identically zero mixture throughout.

For arbitrary real centers and positive variances,
\cite[Theorem~1.2]{SII} gives the upper bound
$Z(m,d)=r(d)(m-1)+d$, where $r(d)=2\lfloor(d+2)/2\rfloor$.
Theorem~\ref{thm:main} shows that this bound is sharp. Every set of
$Z(m,d)$ distinct real points symmetric about zero occurs as the
entire zero set of such a mixture. The construction uses $\mu_i=0$,
distinct variances and weights of parity $d$. These conditions suffice
for attainment. We make no assertion that all extremizers satisfy them.

\paragraph{Scope.} We count distinct real zeros in one variable,
including tangencies. The count assigns one to each zero regardless
of multiplicity.

\paragraph{Why the bound has this shape.} Write $d=2k+e$ with
$k=\lfloor d/2\rfloor$ and $e\in\{0,1\}$.
At center zero a weight of parity $d$ factors as $X^e Q(X^2)$ with
$\deg Q\le k$. For fixed distinct rates $a_i>0$ the exponential
polynomial $F(y)=\sum_i Q_i(y)e^{-a_i y}$ therefore has $m(k+1)$
coefficients to choose. Prescribing $N(m,d)=m(k+1)-1$ zeros imposes
fewer homogeneous linear equations than unknowns. Lemma~\ref{lem:expbound}
rules out additional zeros for a nontrivial solution.
Each positive root in $y=x^2$ gives two roots in $x$, and $e=1$
adds the origin. Thus $Z(m,d)=2N(m,d)+e$.

\section{Preliminaries}

We use the definitions exactly as formalized. Let $m$ and $d$ be natural
numbers.

\begin{definition}
Define $r(d)=2\bigl((d+2)/2\bigr)$ and
$Z(m,d)=r(d)(m-1)+d$, where the divisions are natural-number divisions.
The \emph{mixture} with weights $P$, centers $\mu$ and variances $t$ is
the function \eqref{eq:mixture}, and its \emph{zero set} is
$\{x\in\mathbb{R} : \text{mixture}(P,\mu,t)(x)=0\}$.
\end{definition}

\begin{definition}
The data $(P,\mu,t)$ are \emph{admissible} of degree $d$ when every
$t_i>0$, every $P_i$ has degree at most $d$, and the mixture is not
identically zero. A polynomial $P$ has \emph{parity} $d$ when
$P(-x)=(-1)^d P(x)$ for all $x$.
\end{definition}

Throughout, $\deg P$ denotes the natural degree, with $\deg 0=0$.
The formal checks in Section~\ref{sec:verification} concern the four
parts of Theorem~\ref{thm:main}.

\newpage
\section{Main Results}

\begin{theorem}
\label{thm:main}
Let $m,d$ be natural numbers with $m\ge 1$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.6em]
\item \textbf{Sharp lower bound.} There exist admissible $P,\mu,t$ of
degree $d$ and a finite set $S$ of cardinality $Z(m,d)$ contained in the
zero set of the mixture.
\item \textbf{Exact extremal count.} The set of values $k$ realized as
the number of distinct zeros of an admissible mixture with finite zero
set has greatest element $Z(m,d)$.
\item \textbf{Common-center attainment.} There exist admissible
$P,\mu,t$ with all $\mu_i=0$, $t$ injective, every $P_i$ of parity $d$,
finite zero set, and exactly $Z(m,d)$ distinct zeros.
\item \textbf{Prescribed symmetric zero set.} For every finite set
$S$ of positive reals with $|S|+1=m\,(\lfloor d/2\rfloor+1)$, there exist admissible
$P,\mu,t$ with all $\mu_i=0$, $t$ injective, every $P_i$ of parity $d$,
whose zero set is exactly
$\{\pm\sqrt{s}:s\in S\}$ together with $\{0\}$ when $d$ is odd and
$\varnothing$ when $d$ is even.
\end{enumerate}
\end{theorem}

Part~(b) is the sharpness statement: part~(c) supplies the witness that
$Z(m,d)$ is attained, and Lemma~\ref{lem:upper} supplies the universal
upper bound. Parts~(a), (c), and~(d) are proved in prose by the parity
reduction, the kernel construction, and the zero bound of Sections~\ref{sec:counting}--\ref{sec:expbound}.
Section~\ref{sec:upper} outlines the formal proof of Lemma~\ref{lem:upper}.
The full argument appears in \cite[Theorem~1.2]{SII}.

\section{Counting Identity and Parity Reduction}
\label{sec:counting}

Write $d=2k+e$ with $k=\lfloor d/2\rfloor$ and $e=d\bmod 2$, and set
$N(m,d)=m(k+1)-1$. Since $m\ge 1$, the quantity $m(k+1)$ is at least
$1$, so the natural subtraction in $N$ never truncates; $N(m,d)=0$
exactly when $m=1$ and $k=0$, i.e.\ when $m=1$ and $d\in\{0,1\}$.
This edge case is handled separately in Section~\ref{sec:kernel}.

\begin{lemma}
\label{lem:counting}
For $m\ge 1$, $r(d)=2k+2$ and $Z(m,d)=2N(m,d)+e$.
\end{lemma}

\begin{proof}
If $d=2k$ then $\lfloor (d+2)/2\rfloor=k+1$; if $d=2k+1$ then $\lfloor (d+2)/2\rfloor=\lfloor k+3/2\rfloor=k+1$ as well, using natural-number division throughout.
Hence $r(d)=2k+2$ in both cases, and
\[
  Z(m,d)=(2k+2)(m-1)+2k+e
        =2\bigl(m(k+1)-1\bigr)+e=2N(m,d)+e,
\]
using $m\ge 1$ to expand the natural subtraction.
\end{proof}

The constructive half of the theorem fixes $\mu_i=0$ and distinct
positive variances $t_i$. Put $a_i=1/(2t_i)>0$; distinctness of the
$t_i$ is equivalent to distinctness of the $a_i$. For polynomials
$Q_i$ of degree at most $k$ set $P_i(X)=X^e Q_i(X^2)$ and
\[
  F(y)=\sum_{i=1}^m Q_i(y)e^{-a_i y}.
\]

\begin{lemma}[Parity and degree]
\label{lem:parity}
Each $P_i$ has parity $d$ and $\deg P_i\le d$, and
$P_i(x)=x^e Q_i(x^2)$ for all $x$.
\end{lemma}

\begin{proof}
Evaluating at $-x$ gives $(-x)^e Q_i(x^2)=(-1)^e x^e Q_i(x^2)$, and
$(-1)^e=(-1)^d$ since $e=d\bmod 2$. If $Q_i=0$ then $P_i=0$ and the
degree bound is immediate; otherwise
$\deg P_i\le e+2\deg Q_i\le e+2k=d$.
\end{proof}

\begin{lemma}[Factorization]
\label{lem:factor}
With the notation above, the mixture satisfies
$\text{mixture}(P,\mu,t)(x)=x^e F(x^2)$ for all $x$.
\end{lemma}

\begin{proof}
Since $\mu_i=0$, the $i$-th Gaussian factor is
$\exp(-x^2/(2t_i))=\exp(-a_i x^2)$. Applying
Lemma~\ref{lem:parity} term by term gives the claim.
\end{proof}

\begin{lemma}[Zero sets]
\label{lem:zeroset}
Suppose $S$ is a finite set of $N(m,d)$ distinct positive reals and
$F$ vanishes exactly on $S$. Then the zero set of the mixture is
\[
  \{\sqrt{s}:s\in S\}\cup\{-\sqrt{s}:s\in S\}
  \cup\begin{cases}\{0\},&e=1,\\ \varnothing,&e=0,\end{cases}
\]
of cardinality $2|S|+e=Z(m,d)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:factor}, $x$ is a zero of the mixture exactly when
$x^e F(x^2)=0$. If $x=0$ this holds exactly when $e=1$, because
$0\notin S$ and hence $F(0)\ne 0$. If $x\ne 0$ it holds exactly when
$F(x^2)=0$, i.e.\ when $x^2\in S$, i.e.\ when $x=\pm\sqrt{s}$ for a
unique $s\in S$. The square-root map is injective on positive reals,
so the two images have cardinality $|S|$ and are disjoint from each
other and from $\{0\}$ by sign.
\end{proof}

\section{Independence of Exponential Polynomials}
\label{sec:independence}

The kernel construction below needs to know that a nonzero
exponential polynomial is not identically zero. This is the
independence of distinct exponentials weighted by polynomials.

\begin{lemma}
\label{lem:polylimit}
If a real polynomial $Q$ satisfies $Q(y)\to 0$ as $y\to+\infty$, then
$Q=0$.
\end{lemma}

\begin{proof}
Otherwise, with $n=\deg Q$ and leading coefficient $c\ne 0$, write
$Q(y)=y^n(c+r(y))$ where $r(y)\to 0$. For large $y$,
$|Q(y)|\ge (|c|/2)y^n\ge |c|/2>0$, contradicting $Q(y)\to 0$.
\end{proof}

\begin{lemma}[Independence]
\label{lem:independence}
Let $a_1<\cdots<a_m$ be strictly increasing reals and let $Q_i$ be
real polynomials. If $\sum_i Q_i(y)e^{-a_i y}=0$ for all real $y$,
then every $Q_i=0$.
\end{lemma}

\begin{proof}
Induct on $m$. Dividing the identity by $e^{-a_1 y}$ gives
$Q_1(y)+\sum_{i>1}Q_i(y)e^{-(a_i-a_1)y}=0$.
Each tail term tends to $0$ as $y\to+\infty$, because polynomial
growth is dominated by exponential decay with rate $a_i-a_1>0$.
Hence $Q_1(y)\to 0$, and Lemma~\ref{lem:polylimit} gives $Q_1=0$.
The induction hypothesis applied to the remaining $m-1$ terms, whose
exponents are still strictly increasing, finishes the proof.
\end{proof}

Sorting a finite family by a permutation gives the same conclusion
when the exponents are merely pairwise distinct; we use this form in
Sections~\ref{sec:kernel} and~\ref{sec:expbound}.

\section{The Kernel Construction}
\label{sec:kernel}

\begin{lemma}
\label{lem:kernel}
Let $S$ be a finite set of reals with $|S|<m(k+1)$, and let
$a_1,\dots,a_m$ be distinct reals. There exist polynomials $Q_i$ of
degree at most $k$, not all zero, such that
$\sum_i Q_i(s)e^{-a_i s}=0$ for every $s\in S$.
\end{lemma}

\begin{proof}
The $m$-tuples of polynomials of degree at most $k$ form a vector
space of dimension $m(k+1)$, identified with coefficient arrays
indexed by $(i,j)$ with $0\le j\le k$. Evaluation at the points of
$S$ is a linear map into a space of dimension $|S|$. Since
$|S|<m(k+1)$, this map has a nonzero kernel vector by rank-nullity.
Reading off its coefficients gives polynomials $Q_i$ of degree at most
$k$, not all zero, whose weighted sum vanishes on $S$.
\end{proof}

\begin{remark}
The case $N(m,d)=0$ (i.e.\ $m=1$, $d\in\{0,1\}$) needs no kernel
argument: $S$ is empty and one may take $Q_1=1$, so
$F(y)=e^{-a_1 y}$ is nonzero with no roots. In the formal development
this edge case is handled by the same kernel lemma, since an empty
evaluation set always has a nonzero kernel vector.
\end{remark}

For distinct positive rates the resulting $F$ is nonzero at some
$y>0$. Indeed, the proof of Lemma~\ref{lem:independence} uses only
values at large positive $y$, so vanishing on $(0,\infty)$ would force
all $Q_i$ to vanish. At $x=\sqrt{y}$ the mixture is therefore nonzero
by Lemma~\ref{lem:factor}. It is admissible, and it remains to exclude
zeros of $F$ outside $S$ when $|S|=N(m,d)$.
\section{A Rolle Bound for Exponential Polynomials}
\label{sec:expbound}

For a list of pairs $(a_j,Q_j)$ with every $Q_j\ne 0$ and the $a_j$
pairwise distinct, write
$F(y)=\sum_j Q_j(y)e^{-a_j y}$ and
$W=\sum_j(\deg Q_j+1)$.

The classical extended Chebyshev property gives this bound on each
compact interval~\cite[Section~2]{AKR}. Indeed, a rate $-a_j$ of
multiplicity $\deg Q_j+1$ contributes the basis functions
$y^s e^{-a_jy}$ for $0\le s\le\deg Q_j$. We give a direct proof for
distinct real zeros.

\begin{lemma}[Zero bound]
\label{lem:expbound}
If $F$ is not identically zero, then $F$ has at most $W-1$ distinct
real zeros.
\end{lemma}

\begin{proof}
Induct on the lexicographic pair (number of terms, sum of degrees).
A single term $Qe^{-ay}$ with $Q\ne 0$ vanishes exactly at the roots
of $Q$, at most $\deg Q=W-1$ of them.

For at least two terms, choose $(a_1,Q_1)$ and put
$b_j=a_j-a_1$ for $j>1$. Multiplication by $e^{a_1y}>0$ preserves
the zero set. We have
\begin{align*}
 G(y)&=e^{a_1y}F(y)=Q_1(y)+\sum_{j>1}Q_j(y)e^{-b_jy},\\
 G'(y)&=Q_1'(y)+\sum_{j>1}\bigl(Q_j'(y)-b_jQ_j(y)\bigr)e^{-b_jy}.
\end{align*}
Each $b_j$ is nonzero. If $Q_j$ is a nonzero constant, then
$Q_j'-b_jQ_j=-b_jQ_j$ is a nonzero constant. If $\deg Q_j\ge1$, the
leading term of $-b_jQ_j$ survives since $\deg Q_j'<\deg Q_j$.
Thus every term with $j>1$ retains its degree. Since $0,b_2,\ldots$
are pairwise distinct and at least one term with $j>1$ remains,
Lemma~\ref{lem:independence} gives $G'\not\equiv0$.

If $Q_1$ is constant, its derivative vanishes and we delete that term.
Otherwise the number of terms stays fixed and $\deg Q_1'=\deg Q_1-1$.
In either case the induction pair decreases and the weight of $G'$ is
$W-1$. By induction $G'$ has at most $W-2$ distinct real zeros. If $G$
had $W$ distinct zeros, ordering any $W$ of them and applying Rolle's
theorem in the $W-1$ intervening intervals would contradict this bound.
Hence $F$ has at most $W-1$ distinct real zeros.
\end{proof}

\begin{remark}[Why this closes the construction]
Remove any zero polynomials from the tuple in Lemma~\ref{lem:kernel}.
At least one remains. Each remaining degree is at most $k$, so
$W\le m(k+1)$. Lemma~\ref{lem:expbound} gives at most $N(m,d)$ distinct
real zeros of $F$. The prescribed set $S$ already contains that many,
so it is the entire zero set. Lemma~\ref{lem:zeroset} now gives exactly
$Z(m,d)$ zeros of the mixture.
\end{remark}

\section{The General Upper Bound}
\label{sec:upper}

The common-center reduction does not apply to arbitrary mixtures, so
the upper bound needs a separate argument. It is proved by induction
on $m$, splitting off a component of minimal variance.

\begin{lemma}[General upper bound]
\label{lem:upper}
For every admissible mixture of $m\ge 1$ components of degree at most
$d$, the zero set is finite and has at most $Z(m,d)$ elements.
\end{lemma}

\begin{remark}[Proof outline]
For the full argument see \cite[Theorem~1.2 and Sections~2--3]{SII}.
We outline the formal proof by strong induction on $m$. Let
$v=\min_i t_i$. For each of the $p<m$ indices with $t_i>v$, Gaussian
convolution gives a polynomial $R_i$ of degree at most $d$ such that the
original summand is the convolution of the normalized variance-$v$
Gaussian with $R_i(y)\exp(-(y-\mu_i)^2/(2(t_i-v)))$. Write
\[
 H(y)=\sum_{i:\,t_i>v} R_i(y)\exp\!\left(-\frac{(y-\mu_i)^2}{2(t_i-v)}\right).
\]
If $H\not\equiv0$, then $p\ge1$. Jet interpolation bounds the number of
zeros of the original mixture by $r(d)$ times the number of distinct
minimal-variance centers plus the number of sign changes of $H$.
There are at most $m-p$ such centers. By induction $H$ has at most
$r(d)(p-1)+d$ distinct zeros, so the sum is at most $r(d)(m-1)+d$.

If $H\equiv0$, the remaining mixture is a positive Gaussian factor times
an exponential polynomial. Combining equal rates and removing zero
weights leaves $1\le m'\le m$ terms by admissibility. The bound is
$(d+1)m'-1\le r(d)(m-1)+d$, since $r(d)\ge d+1$.
\end{remark}

\newpage
\section{Assembly}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(a) uses $S=\{1,2,\dots,N(m,d)\}$ (empty when $N(m,d)=0$) with
the rates $a_i=i+1$ in Lemma~\ref{lem:kernel}. Lemma~\ref{lem:factor}
then places the $2N(m,d)+e=Z(m,d)$ symmetric points in the zero set.
For part~(c), keep the same $S$ and rates. Lemma~\ref{lem:expbound}
shows that $F$ has no further zeros. Lemma~\ref{lem:zeroset} gives
the exact zero set and its cardinality $Z(m,d)$.
For part~(d), take the prescribed $S$ instead. The condition
$|S|+1=m(k+1)$ is exactly $|S|=N(m,d)$, and positivity of $S$ makes
the square roots $\pm\sqrt{s}$ distinct and nonzero. Part~(b)
follows from part~(c), which shows $Z(m,d)$ is attained, together
with Lemma~\ref{lem:upper}, which shows no admissible mixture has
more distinct zeros.
\end{proof}

\begin{table}[H]
\centering
\caption{The sharp bound $Z(m,d)$ for small $m$ and $d$. Every entry
is attained by a common-center mixture; no admissible mixture has
more distinct real zeros. The table is a direct evaluation of the
definition and is included for orientation.}
\label{tab:zvalues}
\par\smallskip
\begin{tabular}{c|rrrrrrr}
\toprule
$m\backslash d$ & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
\midrule
1 & 0 & 1 & 2 & 3 & 4 & 5 & 6\\
2 & 2 & 3 & 6 & 7 & 10 & 11 & 14\\
3 & 4 & 5 & 10 & 11 & 16 & 17 & 22\\
4 & 6 & 7 & 14 & 15 & 22 & 23 & 30\\
5 & 8 & 9 & 18 & 19 & 28 & 29 & 38\\
6 & 10 & 11 & 22 & 23 & 34 & 35 & 46\\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification}
\label{sec:verification}

The four parts of Theorem~\ref{thm:main} are formalized in Lean~4
with Mathlib~\cite{mathlib}. The comparator matched their types to the
four statements in \texttt{Challenge.lean}. The Lean default and paranoid
kernels, \texttt{lean4lean}, \texttt{nanoda}, \texttt{con-leche} and
\texttt{con-ron} accepted the proofs. The reference statements are
separate from the solution's import closure.

\begin{table}[H]
\centering
\caption{SHA-256 digests of the two named files and verification results.
The line count covers the transitive imports of \texttt{Main}, including the module itself.}
\label{tab:verification}
\par\smallskip
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{8.6cm}}
\toprule
\texttt{Challenge.lean} & \sha{de6b7fa93da29f43}{67825fc5248de585}{87edae440aebca24}{f35bf79bfdbf9590}\\
\texttt{src/Main.lean} & \sha{0d0d1c67fe497b41}{897b7b45d9a823b5}{27dfec07ca61c6c7}{52b0286b903da41b}\\
Verification & \texttt{lake comparator --paranoid}, all six checks accepted\\
Axioms & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} (all four theorems)\\
Import closure & 41 files, 4503 lines\\
Toolchain & \texttt{leanprover/lean4:v4.35.0}\\
Unfinished goals & none: no \texttt{sorry}, \texttt{admit}, or added axioms in the closure\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}
The proof of Lemma~\ref{lem:upper} uses the Gaussian zero-counting
library from \cite{SII}. In the formal proof of Theorem~\ref{thm:main}(c),
the finiteness assertion also follows from Lemma~\ref{lem:upper}.
In Section~\ref{sec:assembly} it follows directly from the explicit zero set.
\end{remark}


\begin{thebibliography}{9}
\raggedright
\bibitem{AKR}
J.~M. Aldaz, O.~Kounchev and H.~Render,
\emph{Bernstein operators for exponential polynomials},
Constr. Approx. \textbf{29} (2009), 345--367.
\href{https://arxiv.org/abs/0805.1618v1}{arXiv:0805.1618v1}.
\bibitem{SII}
D.~Tarkenton, \emph{Sentinel II: A Quadratic Event Bound for Signed Gaussian Mixtures},
\href{https://hexagonmath.org/abs/2701.01267v1}{Hexagon Math 2701.01267v1}.
\bibitem{mathlib}
The mathlib community, \emph{Mathlib for Lean~4},
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{revision \texttt{56a00585}}.
\end{thebibliography}
\end{document}